\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  letterpaper,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[numbers]{natbib}
\usepackage{xurl}
\usepackage{microtype}
\usepackage{mathrsfs}
\newcommand{\ResearchAssistanceDisclosure}{\small Prepared with substantive AI assistance}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\Large\@title\par}
    \ifx\@author\@empty\else
      \vspace{0.6em}{\normalsize\@author\par}
    \fi
    \vspace{0.5em}
    {\ResearchAssistanceDisclosure\par}
    \vspace{1.4em}
    {\small\@date\par}
  \end{center}
  \vspace{0.5em}
}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Simultaneous point splitting and local equations for algebras with Hilbert function (1{,}d{,}3)},
  pdfauthor={Robert Barritz},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\ifXeTeX

\fi
\ifPDFTeX
\pdftrailerid{}
\pdftrailer{/ID [ <adc07bd70094d5e095f1697a9474a740> <adc07bd70094d5e095f1697a9474a740> ]}
\fi
\ifLuaTeX
\pdfvariable trailerid {[ <adc07bd70094d5e095f1697a9474a740> <adc07bd70094d5e095f1697a9474a740> ]}
\fi

\title{Simultaneous point splitting and local equations for algebras
with Hilbert function (1,d,3)}
\author{Robert Barritz}
\date{Preprint · Version 1 · 15 November 2026}

\begin{document}
\maketitle
\begin{abstract}
We compute the completed local ring of the Hilbert scheme at certain
finite graded algebras with Hilbert function \((1,d,3)\). The algebra
consists of a connected core with trivial negative tangents in a
simple-spectrum chart and \(q\) additional generators whose mixed
products vanish. A variable \(b_z\) describes splitting a reduced point
at generator \(z\), and \(C_{zi}\) describes a mixed coupling. The
completed ring is a power-series ring modulo \(b_zC_{zi}\) for every
incident pair. A pair of isolated generators shares one coupling
variable. The \(2^q\) formal branches are regular coordinate spaces,
with explicit scheme-theoretic intersections. Exactly \(q+1\) global
components pass through the point. The component with \(s\) split points
has \(\binom qs\) formal branches there. An associative family gives an
étale realization in which every nearby algebra retains a nonreduced
local factor. Exact polynomial certificates verify the core hypothesis
for a twelve-generator seed with up to two active couplings over a
uniform label region, and for a separate fixed three-label extension. A
general core satisfies the hypothesis in each core dimension at least
four.
\end{abstract}

\textbf{Assurance status.} The local equations and their applications
are provisional. Independent AI reviewers examined the written argument,
and exact computations checked the certificates for the explicit
applications. Computer checks do not cover every step of the general
completed-ring proof. No qualified human mathematical examination is
documented.

\section{1. The question and the
contribution}\label{the-question-and-the-contribution}

Let a finite local algebra have radical cube zero and a
three-dimensional radical square. Some degree-one generators may
interact with a connected core, whereas others have no mixed products.
An isolated generator can often be deformed so that one reduced point
separates from the remaining scheme. The relevant question is how
several such splitting directions interact with all the other embedded
deformations.

We answer this question when the only negative-degree tangent directions
of the connected core come from translating its support. Section 3
expresses this condition as injectivity of a matrix in the chosen
simple-spectrum coordinates. A variable \(b_z\) describes splitting at
an isolated generator. A variable \(C_{zi}\) describes the remaining
mixed quadratic coupling after two quadratic slices have been
normalized. The complete equations are \[
                         b_zC_{zi}=0.
\] If both endpoints are isolated, the same \(C_{zi}=C_{iz}\) occurs in
the equations for both endpoints. Thus simultaneous splitting is
controlled by the incidence of the mixed pairs. For example, with two
isolated generators \(z\) and \(w\), the same coordinate \(C_{zw}\)
satisfies \(b_zC_{zw}=b_wC_{zw}=0\). On either single-splitting branch
that coupling vanishes. On the branch with neither point split it is
free. The double-splitting branch meets both single-splitting branches
where the square parameter of the additional split vanishes. Section 9
gives a concrete example of these intersections.

The proof addresses the entire embedded deformation problem. Products
involving the degree-two space are allowed in the ambient chart. After
computing all tangent weights, we prove independence of the primary
obstructions modulo every allowed correction. We then construct a finite
free associative family with exactly these equations. Its actual tangent
map supplies the reverse inclusion in the initial ideal. This identifies
the entire completed local ring and gives an étale local realization.

The starting associativity presentation is inherited. In the notation of
Ilten--Meazzini--Petracci, we use their based-algebra scheme with
\(n=d+3\), hence algebra rank \(d+4\), and impose three product
identities coefficientwise. Their Proposition 5.2 provides this ambient
presentation; their Theorem A concerns a different, square-zero base
point \citep[§5.1 and Theorem A]{IMP}. The contribution asserted here is
the solution of the marked local equations under the core hypothesis,
together with the grouping of formal branches into global components
through the specified point and explicit uniform applications. No claim
of priority for general associativity charts or for the existence of
nonsmoothable algebras is intended.

For a core without isolated generators, the negative tangents are only
translations. Once this tangent calculation is established,
nonsmoothability and uncleavability follow from Jelisiejew's
trivial-negative-tangent theorem \citep[Theorem 4.5 and Corollary
4.7]{Jelisiejew2019}. For an isolated generator, the positive splitting
step is also inherited: Douvropoulos--Jelisiejew--Nødland--Teitler's
construction applies directly and gives the same square modification
used here \citep[Proposition 3.7 and Corollary 3.8]{DJNT2017}. Iteration
gives several isolated splits at zero graded velocity. Its ray-family
background is \citep[§5]{CJN2015}. The calculation below determines the
full simultaneous compatibility with the other embedded deformations.

Related nonsmoothable component intersections and point peeling already
occur in \citep[Example 1.7(2)--(3) and Theorem 7.1]{ErmanVelasco}.
Section 8 explains the different residual-embedding condition and the
scope of the comparison. Our contribution is the explicit
shared-variable completed ring, its actual-family realization, and its
branch and intersection schemes.

The core condition is intrinsic: it is trivial negative tangents in the
marked spectral coordinates. A general \((1,r,3)\) core has this
property for every \(r\ge4\), by \citep[Theorem 1.14]{GKS2025} and
\citep[arXiv v5, Theorem 4.9]{Jelisiejew2019}. Section 3.5 supplies the
parameter-space argument putting such a core in the required spectral
and connected-graph locus. This generic existence does not replace the
certificates for the special family in Section 7.

The actual model also identifies the global components through the
specified point: there are \(q+1\), indexed by the number \(s\) of split
points. The component with that index has \(\binom qs\) formal branches.
Section 6.3 proves this using the full parameter space of residual
embeddings, including their quadratic corrections; the formal branch
count alone would not establish this conclusion.

The arithmetic application is deliberately narrower than a general
smoothability classification. Known rank conditions are insufficient in
large embedding dimension, and the generic smoothable rank profile is
already part of the literature \citep[Theorems 1.2 and 1.4, Proposition
4.3(2)]{ErmanVelasco}. Those facts are not proposed as new results here.

\section{2. A local theorem with explicit core
hypotheses}\label{a-local-theorem-with-explicit-core-hypotheses}

Work over \(\mathbb C\). Let \[
A=\mathbb C1\oplus V\oplus W,\qquad
V=\langle x_1,\ldots,x_d\rangle,\quad
W=\langle w_1,w_2,w_3\rangle,
\] with degrees \(0,1,2\), and put \(W(V+W)=0\). Specify multiplication
by \[
\mu_{ij}=x_ix_j
 =\delta_{ij}(w_1+\lambda_iw_2)+B_{ij}w_3,                 \tag{2.1}
\] where \(B\) is symmetric and the complex numbers \(\lambda_i\) are
pairwise distinct. Partition the indices into a core \(R\) and an
isolated set \(D\). Assume:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every row and column of \(B\) indexed by \(D\) is zero, including its
  diagonal.
\item
  The graph on \(R\) whose edges are the nonzero off-diagonal entries of
  \(B\) is connected.
\item
  Three distinct quadratic monomials in the generators indexed by \(R\)
  have linearly independent products \(p_1,p_2,p_3\) in \(W\).
\item
  The normalized matrix \(L_R\) defined in Section 3 is injective.
\end{enumerate}

An isolated generator here has \(x_zx_i=0\) for \(i\ne z\) and
\(x_z^2=w_1+\lambda_zw_2\ne0\). The terminology describes its mixed
products; the hypotheses use the three-dimensional radical square and
impose no Gorenstein condition.

For a fixed first pair of slices \((I,\Lambda)\), the isolated diagonal
condition says that the isolated square values lie in the span of two
vectors of \(W\). In fact, write \(w_1=w'_1+a w'_3\),
\(w_2=w'_2+b w'_3\) and \(w_3=w'_3\). Then \(B\) changes to
\(B+aI+b\Lambda\). The off-diagonal graph and the independence of the
marks are preserved. The normalized core injectivity condition is
intrinsic by Section 3.5. The equations \(a+b\lambda_z=-B_{zz}\) can
always be solved when \(q=|D|\le2\), since the \(\lambda_z\) are
distinct. For a larger \(D\) they require \(B_{zz}\) to be affine linear
in \(\lambda_z\) on \(D\). The theorem below uses this diagonal
normalization.

The third assumption fixes a marking and implies that the algebra has
Hilbert function \((1,d,3)\). No universal injectivity assertion for
arbitrary cores is part of the fourth assumption. In this chart the
fourth assumption is equivalent to trivial negative tangents for the
homogeneous core, as explained in Section 3.5.

Write \[
q=|D|,\qquad G(m)=3\left(\binom{m+1}{2}-3\right),
\qquad G=G(d),
\] \[
E_D=\{\{i,j\}:i<j,\ \{i,j\}\cap D\ne\varnothing\},
\qquad M=|E_D|=q(d-q)+\binom q2.
\] Let \(p=[\operatorname{Spec}A]\) in
\(\mathscr H=\operatorname{Hilb}^{d+4}(\mathbb A^d)\).

\textbf{Theorem 2.1 (local product model).} Under the four assumptions
above, there are tangent coordinates \[
\mathcal U,\ C_e\ (e\in E_D),\ b_z\ (z\in D),
\qquad |\mathcal U|=G+d-M,
\] for which the scalar primary obstruction ideal is \[
I_D=(b_zC_{zi}:z\in D,\ i\ne z).                         \tag{2.2}
\] There is one \(C_e\) for each unordered edge. Moreover, \[
\operatorname{gr}_{\mathfrak m_p}\mathcal O_{\mathscr H,p}
 \simeq\mathbb C[\mathcal U,C,b]/I_D,\qquad
\widehat{\mathcal O}_{\mathscr H,p}
 \simeq\mathbb C[[\mathcal U,C,b]]/I_D.                    \tag{2.3}
\] The completed isomorphism is induced by an actual finite-type family
whose map to \(\mathscr H\) is étale at its origin.

The tangent dimension is \(G+d+q\). The algebra \(A\) is nonsmoothable
as an embedded scheme and as an abstract finite algebra. It is cleavable
if and only if \(q>0\). Here cleavable means that there is a finite flat
family of length \(d+4\) over a pointed integral \(\mathbb C\)-scheme
\((T,t_0)\) of finite type, with fiber \(\operatorname{Spec}A\) at the
distinguished \(\mathbb C\)-point \(t_0\) and disconnected geometric
generic fiber.

The abstract hypotheses isolate precisely what the proof uses. The
specific Cauchy-type entries in Section 7 are needed to certify
injectivity uniformly, not for the local calculation.

\textbf{Corollary 2.2 (branches and intersections).} The minimal primes
of the completed ring are \[
P_T=(b_z:z\in D\setminus T)
       +(C_e:e\cap T\ne\varnothing),\qquad T\subseteq D.   \tag{2.4}
\] Thus there are \(2^q\) regular formal branches. For \(s=|T|\), the
branch dimension is \[
                    G+d+s-s(d-s)-\binom s2.              \tag{2.5}
\] For any nonempty collection of subsets \(T_1,\ldots,T_m\), set
\(T_\cup=\bigcup_jT_j\), \(T_\cap=\bigcap_jT_j\), \(u=|T_\cup|\),
\(h=|T_\cap|\). Their scheme-theoretic intersection is regular, with
ideal \[
\sum_jP_{T_j}=(b_z:z\in D\setminus T_\cap)+(C_e:e\cap T_\cup\ne\varnothing)
\] and dimension \[
                    G+d+h-u(d-u)-\binom u2.              \tag{2.6}
\] The following additional argument groups these formal branches into
global components through the specified point.

\textbf{Corollary 2.3 (global components through the point).} For
\(0\le s\le q\), let \(Z_s\) be the locus of disjoint unions of \(s\)
distinct reduced points and one local scheme of Hilbert function
\((1,d-s,3)\) in \(\mathbb A^d\). Let \(\mathscr C_s\) be the reduced
closed subscheme with underlying space \(\overline{Z_s}\). Exactly the
\(q+1\) distinct global irreducible components
\(\mathscr C_0,\ldots,\mathscr C_q\) pass through \(p\). Their
dimensions are \[
D_s=G(d-s)+d+2sd-s^2+3s
    =G+d+s-s(d-s)-\binom s2.                             \tag{2.7}
\] Writing \(\mathcal S=\mathbb C[[\mathcal U,C,b]]\), the completed
reduced component has the presentation \[
\widehat{\mathcal O}_{\mathscr C_s,p}
 \simeq
 \mathcal S\Big/\bigcap_{\substack{T\subseteq D\\|T|=s}}P_T.
                                                               \tag{2.8}
\] It therefore has \(\binom qs\) regular formal branches at \(p\). For
\(q>0\), the local ring of \(\mathscr H\) at \(p\) and its completion
are reduced, nonnormal, and not Cohen--Macaulay. Sections 6.3--6.4 prove
these statements, including the irreducibility of \(Z_s\) and the
equality of the completed component ideals. They count components
through \(p\), not all components of \(\mathscr H\).

The main notation is collected here.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.8000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(d,\ r=d-q,\ q\) & Ambient dimension, core dimension, and isolated
count \\
\(W\) & Radical square of dimension three \\
\(L_R\) & Core tangent matrix after quotienting by translations \\
\(b_z\) & Splitting parameter for the isolated index \(z\) \\
\(C_{zi}=C_{iz}\) & Shared coupling for an unordered incident pair \\
\(P_T\) & Coordinate prime of the formal branch indexed by \(T\) \\
\(\mathscr C_s\) & Global component with \(s\) split points at a general
member \\
\end{longtable}
}

\section{3. The marked chart and the full tangent
space}\label{the-marked-chart-and-the-full-tangent-space}

\subsection{3.1 The chart over arbitrary
bases}\label{the-chart-over-arbitrary-bases}

Choose the quotient-basis chart with basis
\(1,X_1,\ldots,X_d,p_1(X),p_2(X),p_3(X)\). Let \(P\) be the invertible
constant matrix expressing the three marked products in the \(w\)-basis.
This chart represents unital commutative associative laws on the fixed
free module with the three products fixed. Indeed, the marked equations
express each \(w_a\) as a quadratic polynomial in the \(x_i\). Such a
law is therefore generated by the \(x_i\) and gives a finite free
quotient of the polynomial ring. Conversely, the displayed quotient
basis determines every multiplication coefficient. The constructions are
inverse over every \(\mathbb C\)-algebra, including nonreduced local
Artinian rings.

This is a framed chart for embedded schemes, not a quotient by changes
of basis. In particular, all products \(V W\) and \(W W\) remain ambient
variables.

A tangent is a symmetric unital cochain \(f\), zero on the marked pairs,
whose pairings \[
\mathcal A_f(a,b\mid c)=f(\mu(a,b),c)+\mu(f(a,b),c)
                                                               \tag{3.1}
\] are unchanged under permutations. The weight of a component is its
output degree minus the sum of its input degrees. The linearized
associator preserves weights. There are no positive weights. Weight zero
consists of all maps \(\operatorname{Sym}^2V\to W\) vanishing on the
marks; its dimension is \(G\).

\subsection{3.2 Lower negative weights}\label{lower-negative-weights}

At weight \(-2\) write \[
f(x,y)=a(x,y)1,\quad f(x,w)=D_wx,\quad f(w,w')=F(w,w')\in W.
\] The \(VVW\) equations give \[
F(\mu(x,y),w)+a(x,y)w
    =\mu(D_wx,y)=\mu(x,D_wy).                             \tag{3.2}
\] The identity slice makes \(D_w\) symmetric, and the simple diagonal
slice makes it diagonal. Commutation with the third slice and
connectedness give \(D_wx_i=\ell(w)x_i\) on the core. Since the marked
values of \(a\) vanish and their products span \(W\),
\(F(p,w)=\ell(w)p\) for all \(p,w\in W\). For \(q_i=\mu_{ii}\), equation
(3.2) becomes \[
q_i\otimes(d_i-\ell)=a_{ii}\operatorname{id}_W.
\] A rank-one map cannot be a nonzero scalar identity on a
three-dimensional space. Hence \(a_{ii}=0\) and \(d_i=\ell\) for every
index, including isolated indices. The \(VVV\) equations now imply
\(a=-\ell\circ\mu\): choose independent last arguments in the equality
\((a(x,y)+\ell(\mu(x,y)))z=(a(x,z)+\ell(\mu(x,z)))y\). The three marks
force \(\ell=0\), and then \(a,D,F\) vanish.

At weight \(-3\), the only possible components are \(f(x,w)=\ell_w(x)1\)
and \(f(w,w')\in V\). The same equations read
\(f(\mu(x,y),w)=\ell_w(x)y=\ell_w(y)x\). Independence of \(x,y\) and
surjectivity of \(\mu\) force both components to vanish. At weight
\(-4\) only a scalar-valued \(WW\) component is possible, and
\(f(\mu(x,y),w)=0\) kills it. There are no lower weights.

\subsection{3.3 The precise normalized
matrix}\label{the-precise-normalized-matrix}

Temporarily allow unmarked weight-\(-1\) cochains \[
F:\operatorname{Sym}^2V\to V,\qquad G_1:V\otimes W\to W.
\] A degree-\(-1\) frame change \(\mathcal D(x)=a(x)1\),
\(\mathcal D(w)=L_0w\) adds the coboundary \[
\begin{aligned}
\Delta F(x,y)&=a(x)y+a(y)x-L_0\mu(x,y),\\
\Delta G_1(x,w)&=a(x)w+\mu(x,L_0w).
\end{aligned}                                                   \tag{3.3}
\] For \(a=0\), the \(3d\) parameters of \(L_0\) merely change the
\(W\)-frame. They give a unique representative with the three marked
\(F\)-values zero. They also give a unique representative with the first
output row of \(G_1\) zero, since the first slice of \(\mu\) is the
identity.

In the latter representative write \[
F(x_i,x_j)=\sum_k H_{ijk}x_k,\qquad
G_1(x_i,w)=s_i(w)w_2+\tau_i(w)w_3.
\] The first output slice of (3.1) says that \(H\) is fully symmetric.
The compensated translations with \(L_0(w_1)=-\sum_i a_ix_i\) and
\(L_0(w_2)=L_0(w_3)=0\) change \[
H_{ijk}\ \text{by}\ a_i\delta_{jk}+a_j\delta_{ik}+a_k\delta_{ij}.
\] They are independent and uniquely set \(H_{iii}=0\). For independence
in the embedded tangent space, use \(X_i^3\in\ker(\mathbb C[X]\to A)\)
and \(\partial_a(X_i^3)=3a_i\mu_{ii}\ne0\) if \(a_i\ne0\).

For sorted indices \(i\le j\le k\), \(i<k\), reconstruct \[
H_{ijk}=
\frac{s_i(\mu_{jk})-s_k(\mu_{ij})}{\lambda_k-\lambda_i},
\qquad H_{iii}=0.                                        \tag{3.4}
\] Define \[
E^{(2)}_{ij\mid k}=\lambda_kH_{ijk}+s_k(\mu_{ij}),\qquad
E^{(3)}_{ij\mid k}=\sum_\ell B_{k\ell}H_{ij\ell}
                                      +\tau_k(\mu_{ij}).  \tag{3.5}
\] The matrix \(L\) has the six coordinates of \((s_i,\tau_i)\) at each
index as columns. Its rows, for each sorted triple and each of slices 2
and 3, are \(E_{ik\mid j}-E_{ij\mid k}\) and
\(E_{jk\mid i}-E_{ij\mid k}\) after substitution of (3.4). Equation
(3.4) makes the second difference in slice 2 identically zero. We keep
this row and the other zero rows, including the all-equal triples, to
fix the indexing used in the certificates. Restricting these formulas to
\(R\), without changing the \(\lambda_i\), defines \(L_R\). The
normalization proves \[
\ker L\simeq T_p\mathscr H_{-1}/\operatorname{Trans},
\qquad \dim\operatorname{Trans}=d.                        \tag{3.6}
\]

\subsection{3.4 Isolated square
directions}\label{isolated-square-directions}

Restrict a vector in \(\ker L\) to the core. No external term enters the
third slice, because \(B\) has zero isolated rows and columns. Core
injectivity gives \(s_i=\tau_i=0\) for \(i\in R\), and reconstruction
(3.4) then gives \(H_{ijk}=0\) for \(i,j,k\in R\).

Fix \(z\in D\). Write \(s_{za}=s_z(w_a)\), \(\tau_{za}=\tau_z(w_a)\),
and \(h_i=H_{iiz}\) for \(i\in R\). For distinct core indices \(i,j\),
the mixed base products \(\mu_{iz}\) and \(\mu_{jz}\) vanish. The
second-slice pairings therefore give \[
E^{(2)}_{iz\mid j}=\lambda_jH_{ijz},\qquad
E^{(2)}_{jz\mid i}=\lambda_iH_{ijz},
\] so \[
                    (\lambda_i-\lambda_j)H_{ijz}=0.
\] Distinct eigenvalues imply \(H_{ijz}=0\). Comparing with the third
pairing \(E^{(2)}_{ij\mid z}=B_{ij}s_{z3}\) gives \(B_{ij}s_{z3}=0\).
The core has a nonzero edge, since its graph is connected and its three
distinct quadratic marks require at least two core generators. Hence
\(s_{z3}=0\).

The three third-slice pairings on the same multiset are \[
E^{(3)}_{iz\mid j}=B_{ij}h_i,\qquad
E^{(3)}_{jz\mid i}=B_{ij}h_j,\qquad
E^{(3)}_{ij\mid z}=B_{ij}\tau_{z3}.
\] On every nonzero core edge they imply \(h_i=h_j=\tau_{z3}\). By
connectedness, there is a single scalar \(r_z=\tau_{z3}\) with
\(h_i=r_z\) for all \(i\in R\).

The repeated multiset \(\{i,i,z\}\) now gives the explicit equations \[
\begin{aligned}
E^{(2)}_{ii\mid z}
 &=\lambda_zr_z+s_{z1}+\lambda_i s_{z2},
&E^{(2)}_{iz\mid i}&=\lambda_i r_z,\\
E^{(3)}_{ii\mid z}
 &=\tau_{z1}+\lambda_i\tau_{z2}+B_{ii}r_z,
&E^{(3)}_{iz\mid i}&=B_{ii}r_z.
\end{aligned}
\] Thus, for every core index \(i\), \[
s_{z1}+\lambda_i s_{z2}=(\lambda_i-\lambda_z)r_z,
\qquad
\tau_{z1}+\lambda_i\tau_{z2}=0.
\] Two distinct core eigenvalues imply \[
s_{z1}=-\lambda_zr_z,\quad s_{z2}=r_z,
\qquad \tau_{z1}=\tau_{z2}=0.
\] Finally, on \(\{i,z,z\}\) the second-slice pairings are \[
E^{(2)}_{iz\mid z}=\lambda_zH_{izz},\qquad
E^{(2)}_{zz\mid i}=\lambda_iH_{izz}.
\] Their equality and \(\lambda_i\ne\lambda_z\) give \(H_{izz}=0\).
These comparisons are identities of pairings and do not depend on
whether \(z\) precedes or follows \(i\) in the index order.

It follows that the only possible block at \(z\) is a multiple of
\(k_z\), defined by \[
s_z=(-\lambda_z,1,0),\qquad \tau_z=(0,0,1),              \tag{3.7}
\] with all other \(s,\tau\) blocks zero. Conversely, the marked cochain
\(\beta_z(x_z,x_z)=x_z\), zero on all other pairs, is a tangent: the law
\(x_z^2=\mu_{zz}+h x_z\) is associative when the mixed products with
\(z\) vanish. Apply (3.3) with \[
a_i=-\delta_{iz}/3,\qquad
L_0(w_1)=x_z/3,\qquad L_0(w_2)=L_0(w_3)=0.
\] Its normalized representative is \(-k_z/3\). This uses the
alternative frame section of Section 3.3; that representative need not
itself satisfy the three marked equations, but it represents the same
class in the frame quotient.

Every \(s,\tau\) block is determined by its restriction to
\(R\cup\{z\}\), and the reconstructed \(H\) has no independent
coordinates. The actual kernel vectors just constructed therefore give
\[
\ker L=\bigoplus_{z\in D}\mathbb Ck_z,\qquad
T_p\mathscr H=T_p\mathscr H_0\oplus\operatorname{Trans}
                         \oplus\bigoplus_{z\in D}\mathbb C\beta_z.
                                                               \tag{3.8}
\] The coefficient of the raw marked tangent \(\beta_z\) is the
coordinate \(b_z\) used below; it is not the coefficient of \(k_z\).

\subsection{3.5 General cores and trivial negative
tangents}\label{general-cores-and-trivial-negative-tangents}

For the core alone, Sections 3.2--3.3 identify the normalized kernel
with the full negative tangent space modulo translations. Thus
injectivity of \(L_R\) is the intrinsic condition of trivial negative
tangents (TNT), expressed in the chosen marked spectral coordinates. The
following application of known component and tangent results shows that
this hypothesis is available in every core dimension at least four.

\textbf{Corollary 3.1 (general TNT cores).} Let \(r\geq4\), let \(V\) be
an \(r\)-dimensional complex vector space, and put \[
\Gamma_r=\operatorname{Gr}\!\left(3,\operatorname{Sym}^2V^*\right).
\] There is a nonempty Zariski-open subset
\(\Gamma_r^\circ\subseteq\Gamma_r\) such that every net in
\(\Gamma_r^\circ\) defines a homogeneous algebra of Hilbert function
\((1,r,3)\) with trivial negative tangents and admits bases in which its
multiplication has slices \[
I_r,\qquad \Lambda=\operatorname{diag}(\lambda_1,\ldots,\lambda_r),
\qquad B,
\] where the \(\lambda_i\) are pairwise distinct, \(B\) is symmetric,
and the graph of its nonzero off-diagonal entries is connected. There
are three distinct quadratic monomials whose products form a basis of
the degree-two part. With these marks, the normalized core matrix
\(L_R\) is injective.

Consequently, such a core may be enlarged by any \(q\geq0\) isolated
generators with pairwise distinct additional labels, all different from
the core labels, and with zero additional rows and columns in \(B\). The
local product and formal-branch conclusions of that theorem then apply
with \(d=r+q\).

\textbf{Proof.} Write \(S=\operatorname{Sym}V\) and \(\mathfrak m=(V)\).
If \(S/I\) is local, supported at the origin, and has Hilbert function
\((1,r,3)\), then \(\mathfrak m^3\subseteq I\). Since its embedding
dimension is \(r=\dim S_1\), the map \[
\mathfrak m/\mathfrak m^2
\longrightarrow
(\mathfrak m/I)/(\mathfrak m/I)^2
\] is an isomorphism, so \(I\subseteq\mathfrak m^2\). Removing the terms
of degree at least three from an element of \(I\) leaves an element of
\(I\). Thus \[
I=(I\cap S_2)+\mathfrak m^3.
\] Such centered ideals are precisely the homogeneous ideals
parametrized by \(\Gamma_r\). A local scheme supported elsewhere becomes
one of these after translation.

Let \(Z_r\) be the closure of this local locus in
\(\operatorname{Hilb}^{r+4}(\mathbb A^r)\). By \citep[Theorem
1.14]{GKS2025}, it is a generically reduced elementary component. The
source uses \(n\) for our \(r\) and \(r\) for the radical-square
dimension, which here is \(3\). The required inequality is \[
3\leq \frac{(r-1)(r-2)}6+2,
\] which holds for every \(r\geq4\), and the listed exceptional Hilbert
function \((1,5,4)\) is not involved. By \citep[arXiv v5, Theorem
4.9]{Jelisiejew2019}, a general point of \(Z_r\) has TNT. The v5 proof
uses a general point, with Example 4.10 explaining the correction to the
proof in earlier versions. The family
\(\Gamma_r\times\mathbb A^r\to Z_r\) given by translations dominates
\(Z_r\). Translating a point back to the origin identifies dilation
about its support with standard dilation and carries its translation
directions to the standard translation directions. It follows that some
net in \(\Gamma_r\) has TNT.

The dimension of the negative tangent space is upper semicontinuous on
\(\Gamma_r\): on each quotient-basis chart it is the kernel dimension of
a finite matrix of linearized graded associativity equations. The \(r\)
translation tangents are independent in characteristic zero. Hence the
condition that this dimension be \(r\), equivalently TNT by
\citep[Corollary 4.7]{Jelisiejew2019}, is a nonempty open condition.
Denote this open subset by \(\Gamma_r^{\mathrm{TNT}}\).

Consider the irreducible space \(F_r\) of ordered linearly independent
triples of symmetric forms, which is the frame bundle over \(\Gamma_r\).
On it impose the following conditions: \(Q_0\) is invertible;
\(Q_0^{-1}Q_1\) has distinct eigenvalues; and the common centralizer of
\(Q_0^{-1}Q_1\) and \(Q_0^{-1}Q_2\) consists of scalars. These are open
conditions. The last is a rank condition on the map \[
\operatorname{End}(V)\longrightarrow\operatorname{End}(V)^2,
\qquad
X\longmapsto
\bigl([X,Q_0^{-1}Q_1],[X,Q_0^{-1}Q_2]\bigr).
\] They are jointly nonempty: take \(Q_0=I_r\), \(Q_1\) diagonal with
distinct entries, and \(Q_2\) the symmetric adjacency matrix of a path
on \(r\) vertices. A matrix commuting with \(Q_1\) is diagonal;
commuting also with that path matrix makes all of its diagonal entries
equal.

This nonempty open subset of \(F_r\) intersects the inverse image of
\(\Gamma_r^{\mathrm{TNT}}\), because \(F_r\) is irreducible. The
frame-bundle projection is open, so its image contains a nonempty open
subset \(\Gamma_r^\circ\) of \(\Gamma_r\).

For a frame in the intersection, \(Q_0^{-1}Q_1\) is self-adjoint for
\(Q_0\). Its distinct eigenlines are mutually \(Q_0\)-orthogonal and
each is nonisotropic: an isotropic eigenvector would be orthogonal to
the entire eigenbasis and contradict nondegeneracy of \(Q_0\). Rescaling
eigenvectors over \(\mathbb C\) puts the first two slices in the form
\(I_r,\Lambda\). The third slice remains symmetric. In this basis the
common centralizer consists of diagonal matrices
\(\operatorname{diag}(a_i)\) satisfying \[
(a_i-a_j)B_{ij}=0.
\] It consists of scalars exactly when the graph of \(B\) is connected.

Choose an edge \(ij\) of that graph. In the degree-two basis
corresponding to the three slices, the products of
\(x_i^2,x_j^2,x_ix_j\) have determinant \[
\det\begin{pmatrix}
1&1&0\\
\lambda_i&\lambda_j&0\\
B_{ii}&B_{jj}&B_{ij}
\end{pmatrix}
=(\lambda_j-\lambda_i)B_{ij}\neq0.
\] These are the required three distinct monomial marks. In the
resulting marked spectral chart, Sections 3.2--3.3 give \[
T_{<0}=T_{-1},
\qquad
\ker L_R\simeq T_{-1}/\operatorname{Trans}.
\] TNT therefore implies \(\ker L_R=0\). Finally, adjoining isolated
indices as in the statement preserves the core, the marks and core
injectivity, and directly satisfies the remaining assumptions of Theorem
2.1. \(\square\)

This corollary is generic in the net of quadrics. It does not assert
injectivity for arbitrary prescribed spectral labels or for the explicit
rank-two commutator family in Section 7, whose uniform conclusions
require their separate certificates.

We use the modern statement \citep[Theorem 1.14]{GKS2025}; its Remark
1.15 records the dimension-five qualification in Shafarevich's original
argument. The exceptional Hilbert function \((1,5,4)\) is not needed
here. The identity-first-slice and simple-spectrum normalization are
already present in \citep[Lemma 4]{Shafarevich1990}; generic TNT
existence and these normalizations are inherited ingredients.

\section{4. Primary obstructions modulo all
corrections}\label{primary-obstructions-modulo-all-corrections}

\subsection{4.1 Normalized graded
velocities}\label{normalized-graded-velocities}

Write a weight-zero velocity as three symmetric matrices
\(A^{(1)},A^{(2)},A^{(3)}\), zero on the marked pairs. For each
\(\{i,j\}\in E_D\), solve \[
X_{ij}+X_{ji}=-A^{(1)}_{ij},\qquad
\lambda_iX_{ij}+\lambda_jX_{ji}=-A^{(2)}_{ij}.              \tag{4.1}
\] Set all other entries of \(X\) to zero. The determinant is
\(\lambda_j-\lambda_i\ne0\). The infinitesimal generator change
\(x'_i=x_i+\epsilon\sum_kX_{ki}x_k\) removes the first two incident
off-diagonal entries. It leaves the core marks fixed to first order,
because base mixed products between core and isolated indices vanish.

Define \[
C_{ij}=A^{(3)}_{ij}+(X^{\mathsf T}B+BX)_{ij},
\qquad \{i,j\}\in E_D.                                   \tag{4.2}
\] This change of velocity coordinates is triangular and invertible. The
removed \(2M\) entries remain as orbit coordinates, and the \(d\)
translations remain as further free coordinates; no embedded direction
has been quotiented out. After removing those affine velocities, the
tangent representative is \[
f=\alpha+\sum_{z\in D}b_z\beta_z,\qquad
\alpha(x_z,x_i)=C_{zi}w_3\quad(i\ne z),                   \tag{4.3}
\] where \(\alpha\) has weight zero.

\subsection{4.2 The source and the entire correction
space}\label{the-source-and-the-entire-correction-space}

Let \(\partial_\mu\) be the linearized associator on all symmetric
unital cochains, and let \(\partial_{\mu,\mathrm{mark}}\) denote its
restriction to cochains vanishing on the three marked pairs. For a
second-order marked law \(\mu+\epsilon f+\epsilon^2\gamma\), the
second-order associativity equation is \[
                 \partial_{\mu,\mathrm{mark}}\gamma+Q(f)=0.
                                                               \tag{4.4}
\] The correction \(\gamma\) is arbitrary in this marked cochain space;
it is not assumed to be a cocycle.

Set \(\beta=\sum_z b_z\beta_z\). In the raw quadratic pairing
\(f(f(a,b),c)\), an inner \(\alpha\) lands in \(W\) and contributes
zero. The two-square terms cancel on all-equal triples. The only
remaining pairing, before taking associator differences, is \[
\alpha(\beta(x_a,x_b),x_c)
   =\sum_{z\in D}b_z\delta_{az}\delta_{bz}\alpha(x_z,x_c).
\] For \(c\ne z\), the normalization in Section 4.1 gives
\(\alpha(x_z,x_c)=C_{zc}w_3\). For \(c=z\) the two identical pairings
cancel in the associator. This explains why the remaining graded
coordinates do not enter this computation.

For \(i\ne z\), define a raw third-slice pairing tensor \(r_{z,i}\) by
\(r_{z,i}(z,z\mid i)=1\) and all other entries zero. For a sorted triple
\(a\le b\le c\), its two difference entries are \[
\left(
r_{z,i}(a,c\mid b)-r_{z,i}(a,b\mid c),\quad
r_{z,i}(b,c\mid a)-r_{z,i}(a,b\mid c)
\right).
\] Let \(m_{z,i}\) be the resulting vector in the row-indexed target
space of \(L\): its second-slice entries are zero, and its only nonzero
third-slice block is \[
\begin{array}{c|c|c}
\text{index order}&\text{sorted triple}&
       \text{two third-slice difference entries}\\
\hline
i<z&(i,z,z)&(0,1)\\
z<i&(z,z,i)&(-1,-1).
\end{array}
\] Write \(\widetilde m_{z,i}\) for its extension to the full associator
target, with zero first-slice and remaining entries. Then \[
Q(f)=\sum_{z\in D,\ i\ne z}b_zC_{zi}\widetilde m_{z,i}.
                                                               \tag{4.5}
\] There is no factor of two: the expansion has one \(f\circ f\) term,
and only its inner-square/outer-\(\alpha\) composition survives on these
multisets.

We prove independence even modulo the larger unmarked correction image.
Suppose \(\partial_\mu\gamma+\sum_{z,i}\nu_{z,i}\widetilde m_{z,i}=0\)
for an arbitrary unmarked cochain \(\gamma\). The source has weight
\(-1\), and \(\partial_\mu\) preserves weights, so only the
weight-\(-1\) part of \(\gamma\) can cancel it. Add the frame
coboundaries of degree \(-1\) linear maps to make the normalization
below. These coboundaries lie in \(\ker\partial_\mu\), by
differentiating the associativity identity along a change of frame. Use
them to make the first output row of \(G_1\) zero. The zero first source
slice makes \(H\) symmetric. A compensated translation then sets
\(H_{iii}=0\). The zero second source slice permits reconstruction
(3.4), leaving \[
                  L\eta+\sum_{z,i}\nu_{z,i}m_{z,i}=0.    \tag{4.6}
\] Thus normalization is applied to an arbitrary correcting cochain
satisfying the inhomogeneous equation, not only to cocycles.

Restrict (4.6) to the core. The sources disappear, and injectivity gives
\(s_i=\tau_i=0\) for \(i\in R\). For \(z\in D\) and \(i\in R\),
reconstruction gives \(H_{izz}=0\): its numerator contains only
\(s_i(\mu_{zz})\) and \(s_z(\mu_{iz})\), both zero. This applies in
either index order. Consequently both raw correction pairings on
\(\{i,z,z\}\) vanish: \[
\begin{aligned}
E^{(3)}_{zz\mid i}
 &=\sum_{\ell\in R}B_{i\ell}H_{zz\ell}
                        +\tau_i(\mu_{zz})=0,\\
E^{(3)}_{iz\mid z}
 &=\sum_\ell B_{z\ell}H_{iz\ell}
                        +\tau_z(\mu_{iz})=0.
\end{aligned}
\] The only source on this multiset is \(m_{z,i}\). The displayed table
shows a nonzero difference entry in both orders, so \(\nu_{z,i}=0\).

Each restriction to \(R\cup\{z\}\) is now homogeneous. Section 3.4 gives
\(\eta=\sum_z c_zk_z\), hence \(L\eta=0\). The remaining sources have
two isolated indices. Their repeated multisets \(\{z,z,i\}\) are
distinct for distinct ordered pairs; in particular
\(\{z,z,i\}\ne\{i,i,z\}\) when \(i\ne z\). Their remaining coefficients
therefore vanish as well.

All \(q(d-1)\) source classes are independent modulo the full unmarked
correction image, and hence modulo its marked subspace. Dual linear
functionals extract each \(b_zC_{zi}\) from (4.5), while every scalar
obstruction component is a linear combination of these products. When
\(z,i\in D\), the two distinct sources have coefficients \(b_zC_{zi}\)
and \(b_iC_{zi}\) with the same shared edge variable \(C_{zi}=C_{iz}\).

\subsection{4.3 Universal re-marking and initial
equations}\label{universal-re-marking-and-initial-equations}

Let \(S\) be the polynomial ring in all tangent velocities and work over
\(S[\epsilon]/(\epsilon^3)\). Put \(f_0=\alpha+\sum_z b_z\beta_z\) and
start with the marked trial law \(\mu+\epsilon f_0\). Apply the affine
generator changes and reconstruct the \(W\)-frame from the three
transported marked products by the fixed marking matrix. The frame and
its inverse have polynomial coefficients modulo \(\epsilon^3\) because
their constant matrices are the identity.

Write the transported law as \[
 g\cdot(\mu+\epsilon f_0)
   =\mu+\epsilon f_{\mathrm{full}}+\epsilon^2\gamma_0.
\] Here \(f_{\mathrm{full}}\) adds the orbit and translation velocities
to \(f_0\), and \(\gamma_0\) is a marked correction cochain. The
associator of the trial law is \(\epsilon^2 Q(f_0)\) because \(f_0\) is
a cocycle. Naturality under transport and \(g\equiv I\bmod\epsilon\)
give \[
 Q(f_{\mathrm{full}})+\partial_{\mu,\mathrm{mark}}\gamma_0=Q(f_0).
\] This identity over \(S\) makes the orbit and translation cross-terms
exact coefficientwise. Consequently the scalar obstruction ideal in the
full tangent coordinates is \(I_D\) in (2.2).

More explicitly, let \(C^2_{\mathrm{mark}}\) be the space of symmetric
bilinear cochains that vanish whenever an input is \(1\) or the input
pair is one of the three marked pairs, and let \(C^3\) be the full
associator target, with all input and output weights retained. The
second-order obstruction is the class \[
[Q(f)]\ \in\
C^3/\partial_{\mu,\mathrm{mark}}(C^2_{\mathrm{mark}}).
\] The correction cochain is arbitrary in \(C^2_{\mathrm{mark}}\); it
need not be a cocycle. Section 4.2 proves independence even after
quotienting by the larger image of all unmarked corrections. Re-marking
over the universal velocity ring then identifies the scalar ideal of
these classes with \(I_D\) in the original marked coordinates.

Choose a linear complement to \(\ker\partial_{\mu,\mathrm{mark}}\) in
the ambient marked-law coordinates. Independent equations with
invertible linear part solve those normal variables formally with zero
linear terms. The remaining quadratic initial equations are the scalar
classes of \(Q\) modulo
\(\operatorname{im}\partial_{\mu,\mathrm{mark}}\). Thus, if \[
\operatorname{gr}\mathcal O_{\mathscr H,p}
    =\mathscr P/K,\qquad
\mathscr P=\operatorname{Sym}_{\mathbb C}(T_p^*\mathscr H),
\] we have \(I_D\subseteq K\). This is the primary-obstruction step,
comparable with the second-order truncation in \citep[§3.3, Corollary
1]{Jelisiejew2024}. It does not yet identify the full completion.

\section{5. The actual family and the completed
isomorphism}\label{the-actual-family-and-the-completed-isomorphism}

\subsection{5.1 An associative law over the product
ideal}\label{an-associative-law-over-the-product-ideal}

Let \(\Delta:\operatorname{Sym}^2V\to W\) vanish on the three marks,
have its first two entries zero on \(E_D\), and have third entries
\(C_e\) there. Add two directed variables \(Y_{ij},Y_{ji}\) for each
edge in \(E_D\), with all other entries of \(Y\) zero, and translation
variables \(\rho_i\). There are \(G-2M\) entries of \(\Delta\),
including the \(M\) variables \(C_e\). Hence the other parameters number
\[
                    (G-3M)+2M+d=G+d-M.
\] They form \(\mathcal U\).

Over \(S_{\rm mod}=\mathbb C[\mathcal U,C,b]/I_D\) define \[
x_ix_j=Q_{ij}+\delta_{ij}b_ix_i,\qquad
Q_{ij}=\mu_{ij}+\Delta_{ij},\qquad b_i=0\ (i\in R),
\qquad W(V+W)=0.                                         \tag{5.1}
\] For triples of generators, \[
(x_ix_j)x_k=\delta_{ij}b_i
                    (Q_{ik}+\delta_{ik}b_ix_i).
\] All-equal triples agree. The only other possible discrepancy has a
repeated isolated index \(z\) and another index \(i\), and is
\(b_zC_{zi}w_3=0\). Products involving \(W\) give no additional
conditions. Thus (5.1) is associative over the quotient ring itself,
including after nonreduced base change. The module is free of rank
\(d+4\), and the old marks show that the \(x_i\) generate.

Put \[
                 g_i=\rho_i1+\sum_j(I+Y)_{ji}x_j.         \tag{5.2}
\] Localize at \(\det(I+Y)\) and at the determinant of the quotient
basis formed by \(1,g_i\) and the three marked \(g\)-products. Both
determinants are units at the origin. This produces an actual map
\(\Phi:M_0\to\mathscr H\).

\subsection{5.2 Every coordinate of the
derivative}\label{every-coordinate-of-the-derivative}

For an incident pair, the derivative in \(Y\) has first two slice
entries \[
A^{(1)}_{ij}=Y_{ij}+Y_{ji},\qquad
A^{(2)}_{ij}=\lambda_iY_{ij}+\lambda_jY_{ji}.
\] The associated two-by-two block is invertible. The target normalizing
matrix in (4.1) is \(X=-Y\), so (4.2) pulls back to
\(\Delta^{(3)}_{ij}=C_{ij}\) exactly in degree one.

Differentiating in \(b_z\) gives the raw marked tangent \(\beta_z\),
with coefficient one. Its normalized factor \(-1/3\) from (3.7) is
irrelevant to this raw coordinate. Differentiating in \(\rho\) gives the
embedded translations after re-marking. More explicitly, let
\(L_\rho:W\to V\) be the unique map whose value on a marked product
\(\mu_{ab}\) is \(\rho_ax_b+\rho_bx_a\). Then the marked translation
cochain is \[
\begin{aligned}
F_\rho(x_i,x_j)&=\rho_ix_j+\rho_jx_i-L_\rho\mu_{ij},\\
G_\rho(x_i,w)&=\rho_iw+\mu(x_i,L_\rho w).
\end{aligned}
\] This is (3.3), and its class is the translation with parameter
\(\rho\). The remaining entries of \(\Delta\) give the other graded
directions. Together with the invertible orbit blocks, these formulas
identify the whole tangent map. The ideal \(I_D\) involves only \(C\)
and \(b\). Choose the remaining target coordinates \(\mathcal U\) as the
inverse images of the remaining source coordinates under the cotangent
isomorphism. This gives a basis extending \(C,b\) and makes the induced
map on degree-one generators the specified identification.

\subsection{5.3 Both initial-ideal
inclusions}\label{both-initial-ideal-inclusions}

Let \(A_{\rm loc}=\mathcal O_{\mathscr H,p}\) and
\(B_{\rm loc}=\mathcal O_{M_0,0}\). The source is a homogeneous quotient
localized at its origin and at further units, so under the verified
degree-one identification, \[
                      \operatorname{gr}B_{\rm loc}
                        =\mathscr P/I_D.
\] The actual map \(\Phi\) induces \[
\mathscr P\longrightarrow
\operatorname{gr}A_{\rm loc}=\mathscr P/K
\longrightarrow\operatorname{gr}B_{\rm loc}=\mathscr P/I_D.
                                                               \tag{5.3}
\] The composite is the canonical quotient on degree-one generators,
hence on all of \(\mathscr P\). Its kernel is \(I_D\), so
\(K\subseteq I_D\). The opposite inclusion was proved in Section 4.3.
Therefore \(K=I_D\), and the actual associated-graded map is an
isomorphism. This factorization rules out additional initial equations
in every degree.

The residue fields are \(\mathbb C\). Induction using the exact
sequences for successive maximal-ideal powers gives
\(A_{\rm loc}/\mathfrak m^n\simeq B_{\rm loc}/\mathfrak n^n\) for all
\(n\). Their inverse limit gives (2.3) through the actual local map.
Both rings are Noetherian and the map is essentially of finite type. The
completion criterion makes it étale \citep[Lemma 41.11.3, Tag
039M]{StacksEtale}. Shrink to its étale locus; its image is open
\citep[Tag 03WT]{StacksOpen}. No Zariski-local isomorphism has been
asserted.

\section{6. Branch geometry and
nonsmoothability}\label{branch-geometry-and-nonsmoothability}

\subsection{6.1 Formal coordinate
branches}\label{formal-coordinate-branches}

In the power-series ring, \[
                              I_D=\bigcap_{T\subseteq D}P_T.
                                                               \tag{6.1}
\] One inclusion follows because every generator \(b_zC_{zi}\) is in
every \(P_T\). Conversely, let a monomial avoid all such products and
take \(T\) to be the set of its occurring \(b\)-variables. The monomial
contains no \(C_e\) touching \(T\) and no \(b_z\) outside \(T\), so it
avoids \(P_T\). Membership in these finitely generated monomial ideals
is coefficientwise for power series, proving (6.1).

The coordinate primes are incomparable. If \(z\in T\setminus T'\), then
\(b_z\in P_{T'}\setminus P_T\). For any core index \(i\),
\(C_{iz}\in P_T\setminus P_{T'}\). Thus these are exactly the minimal
primes. Counting the removed \(q-s\) square variables and
\(s(d-s)+\binom s2\) edge variables gives (2.5). Summing the coordinate
ideals gives (2.6), proving the intersection statement. In particular,
for \(q\ge1\) the common intersection of all branches is the
\(\mathcal U\)-space of dimension \(G+d-M\).

The ring is reduced. For \(q>0\) it is not equidimensional: the branch
with no splitting has dimension \(G+d\), whereas a branch with one
splitting has dimension \(G+2\). Its largest branch has dimension
\(G+d\); there is no inference that a regular branch parametrizes
smoothable finite algebras.

\subsection{6.2 Residual factors of every geometric
fiber}\label{residual-factors-of-every-geometric-fiber}

In any geometric fiber of (5.1), let \(T=\{z\in D:b_z\ne0\}\) and write
\(q_z=Q_{zz}\). The relations force all \(C_{zi}\) with \(z\in T\),
\(i\ne z\) to vanish. Direct multiplication gives orthogonal idempotents
\[
                         e_z=\frac{x_z}{b_z}+\frac{q_z}{b_z^2},
                    \qquad z\in T.
\] Each factor \(Ae_z\) is one reduced point. Put
\(e_0=1-\sum_{z\in T}e_z\). The residual factor has basis \[
                     e_0,\quad x_i\ (i\notin T),\quad w_1,w_2,w_3.
\] For a split generator, \(e_0x_z=-q_z/b_z\) may be nonzero; it already
lies in \(W\). The displayed basis is independent in the original free
module and spans the residual factor.

Its radical is the span of the remaining \(x_i\) and \(W\). Its square
is exactly \(W\), since the three core marks remain, and its cube is
zero. It is therefore a nonreduced local factor, of length \[
                           d+4-|T|\ge |R|+4.
\] Every geometric fiber of the model is nonreduced, including arbitrary
permitted graded velocities. The étale open image is an open
neighborhood of \(p\) disjoint from the reduced locus, so \(p\) is
outside the closure of that locus.

For an abstract finite flat smoothing, lift the special generators to
\(y_i\). Near the special point the marked list
\(1,y_i,p_1(y),p_2(y),p_3(y)\) is a basis by its nonzero determinant. It
therefore gives an embedding in \(\mathbb A^d\) and contradicts the
embedded conclusion.

For \(q>0\), the positive cleavage step is exactly the construction of
\citep[Proposition 3.7 and Corollary 3.8]{DJNT2017}. Take \(c=1\) and
\(\alpha_1=X_z\). The products \(x_zx_i\) vanish for \(i\ne z\), while
\(x_z\) survives modulo the other generators by independence of their
degree-one classes. The three core marks express \(Q_{zz}\) as a
quadratic polynomial in the other generators. Restriction to the
\(X_z\)-axis is therefore defined by \(X_z^2=0\). The cited construction
replaces \[
X_z^2-Q_{zz}\quad\text{by}\quad X_z^2-tX_z-Q_{zz},
\] which is the law (5.1) with one \(b_z=t\) and all graded velocities
zero. Its finite free family over \(\mathbb C[t]\) has disconnected
geometric generic fiber.

The construction can be iterated on the residual factor to split several
isolated generators at zero graded velocity. What remains specific to
the local-ring calculation is the simultaneous compatibility with
arbitrary permitted graded velocities and the scheme structure of all
branches and intersections.

If \(q=0\), every geometric fiber in the model is local. The open-image
and generator-lifting argument excludes a finite flat family with
disconnected geometric generic fiber: an open neighborhood of the
distinguished point of an integral base also contains its generic point.
This recovers the uncleavability implication already supplied by
\citep[Theorem 4.5 and Corollary 4.7]{Jelisiejew2019} once Section 3 has
established trivial negative tangents. This completes Theorem 2.1.

\subsection{6.3 From formal branches to global
components}\label{from-formal-branches-to-global-components}

We prove Corollary 2.3. First the locus \(Z_s\) must include all
embeddings of the residual factor. Put \(m=d-s\) and let its support be
\(u\in\mathbb A^d\). Write \(V_u=\langle X_i-u_i\rangle\). An ideal with
residual Hilbert function \((1,m,3)\) contains \(\mathfrak m_u^3\), so
it is determined in \[
\mathbb C[X]/\mathfrak m_u^3
 =\mathbb C\oplus V_u\oplus\operatorname{Sym}^2V_u.
\] Let \(F\subset V_u\) be the kernel of the map to the residual
cotangent space; thus \(\dim F=s\) and \(E=V_u/F\) has dimension \(m\).
The quadratic kernel \(K\) contains \(FV_u\), since multiplying a
relation with linear part in \(F\) by a linear form kills its quadratic
correction modulo \(\mathfrak m_u^3\). It follows that the quadratic
data are exactly a quotient \[
\pi:\operatorname{Sym}^2E\twoheadrightarrow W,\qquad\dim W=3.
\] Modulo \(K\), the remaining ideal lies in \(F\oplus W\) and projects
isomorphically onto \(F\). It is the graph of a unique map
\(\ell:F\to W\). Conversely, these data define the ideal generated by
\(K\), \(\mathfrak m_u^3\), and \(f-\widetilde\ell(f)\) for \(f\in F\),
where a tilde denotes any quadratic lift. Multiplication preserves that
ideal because \(FV_u\subset K\). Its quotient has radical square \(W\),
radical cube zero, and cotangent space \(E\).

Thus all residual embeddings are parametrized by the total space of
\(\operatorname{Hom}(\mathcal F,\mathcal W)\) over the relative
Grassmannian of three-dimensional quotients of
\(\operatorname{Sym}^2\mathcal E\), itself over
\(\mathbb A^d\times\operatorname{Gr}(s,d)\). The tautological bundles
are denoted by calligraphic letters. The graph construction is algebraic
and locally gives a free quotient with basis \(1\), \(m\) linear
classes, and three quadratic classes. This is an irreducible parameter
scheme of dimension \[
d+s(d-s)+G(m)+3s.                                       \tag{6.2}
\] In particular, the \(3s\) parameters of \(\ell\) cannot be omitted.
They record the nonhomogeneous residual relations already visible in
\(e_0x_z=-Q_{zz}/b_z\). The parameter space records the quotient \(W\)
intrinsically, so no frame parameters enter the dimension count.

Now choose \(s\) ordered points distinct from one another and from
\(u\). This is a nonempty open subset of the product with
\((\mathbb A^d)^s\). Disjoint union gives a finite flat family of length
\(d+4\) and a map to \(\mathscr H\) whose image is \(Z_s\). Every
geometric fiber over its image has \(s!\) points: the residual ideal
recovers the above data, and only the ordering of the reduced points is
forgotten. Hence \(Z_s\) is irreducible and constructible, and its
dimension is (6.2) plus \(sd\), namely (2.7).

Shrink the actual model map \(\Phi:M\to\mathscr H\) to an étale
neighborhood of the origin. Each coordinate component \(M_T\) still has
its generic point \(\eta_T\) in that neighborhood. At \(\eta_T\),
exactly the \(b_z\) with \(z\in T\) are nonzero. After algebraic closure
of its residue field, Section 6.2 splits off \(s=|T|\) reduced factors
and leaves a local factor of Hilbert function \((1,d-s,3)\). The
remaining core marks guarantee that its radical square still has
dimension three. The point coordinates are \(\rho_i+b_z(I+Y)_{zi}\) and
the residual support is \(\rho\); invertibility of \(I+Y\) makes these
supports distinct. Therefore \(\Phi(\eta_T)\in Z_s\).

Flat going-down sends a minimal prime of the source to a minimal prime
of the target: a smaller target prime would lift to a smaller source
prime \citep{StacksGoingDown}. Thus \(\Phi(\eta_T)\) is the generic
point of a global component through \(p\). The étale map is
quasi-finite, so this component has the same dimension \(D_s\) as
\(M_T\). It is contained in the irreducible closure of \(Z_s\), which
also has dimension \(D_s\). The two closures are equal. All \(T\) of
cardinality \(s\) therefore give \(\mathscr C_s\).

Conversely, let \(\mathcal A=\mathcal O_{\mathscr H,p}\) and
\(\mathcal B=\mathcal O_{M,0}\). Going-down from the maximal ideal of
\(\mathcal B\) lifts any minimal prime of \(\mathcal A\) to a prime of
\(\mathcal B\). A minimal prime below that lift contracts to the same
minimal prime of \(\mathcal A\). Thus the coordinate branches exhaust
all global components through \(p\). The three distinct core marks imply
\(r=d-q\ge2\), and \[
D_{s+1}-D_s=s+2-d\le1-r<0
\quad(0\le s<q).
\] Consequently the \(q+1\) components are distinct.

It remains to identify their scheme structures after completion. Let
\(\mathfrak a_s\subset\mathcal A\) define the reduced component
\(\mathscr C_s\). The scheme-theoretic pullback is étale over the
reduced component, so its local ring is reduced \citep{StacksReduced}.
Write \(\mathfrak p_T\) for the coordinate prime of \(\mathcal B\) that
extends to \(P_T\) in the completion. Every prime minimal over
\(\mathfrak a_s\mathcal B\) contracts to \(\mathfrak a_s\) by flat
going-down: a prime below it over \(\mathfrak a_s\) also contains
\(\mathfrak a_s\mathcal B\). Going-down for \(\mathcal A\to\mathcal B\)
then puts a minimal prime of \(\mathcal B\) over \(\mathfrak a_s\) below
it. The coordinate primes with \(|T|=s\) are exactly those with this
contraction. Therefore the actual ideal equality is \[
\mathfrak a_s\mathcal B=\bigcap_{|T|=s}\mathfrak p_T.       \tag{6.3}
\] Flat completion preserves this finite intersection
\citep{StacksCompletion}. The completed isomorphism furnished by the
actual map identifies \(\widehat{\mathcal A}\) with
\(\widehat{\mathcal B}=\mathcal S/I_D\). Completing (6.3) and
quotienting proves (2.8). Its incomparable coordinate primes give
exactly \(\binom qs\) formal branches.

\subsection{6.4 Reducedness, normality, and
depth}\label{reducedness-normality-and-depth}

The intersection \(I_D=\bigcap_TP_T\) makes the completed local ring
reduced, and faithful flatness of completion gives reducedness of the
local ring. For \(q>0\), both rings have multiple minimal primes: there
are \(q+1\) in the local ring and \(2^q\) in its completion. A normal
local ring is a domain, so both are nonnormal.

The completed ring is a quotient of the regular power-series ring
\(\mathcal S\). Its branches with \(|T|=0\) and \(|T|=1\) have
dimensions \(G+d\) and \(G+2\). Since \(q>0\) and \(r\ge2\), one has
\(d\ge3\), so these dimensions differ. A Cohen--Macaulay Noetherian
local ring is equidimensional, by \citep{StacksUnmixed} applied to the
ring as a module over itself. The dimension difference proves that the
completion is not Cohen--Macaulay. Completion preserves
Cohen--Macaulayness \citep{StacksCMCompletion}, giving the same
conclusion for the local ring.

\section{7. An explicit family and uniform core
certificates}\label{an-explicit-family-and-uniform-core-certificates}

\subsection{7.1 The fixed seed}\label{the-fixed-seed}

Let the old labels be \(O=\{1,\ldots,12\}\), with \[
v=(7,29,54,13,69,5,79,46,28,88,31,61),
\] \[
(B_{ii})_{i\in O}=(-12,4,17,-9,26,-13,2,6,1,-10,3,5),
\qquad B_{ij}=\frac{v_j-v_i}{i-j}\quad(i\ne j\in O).
\] The first two slices are the identity and the diagonal matrix of
actual labels. For each added label \(z\), set
\(B_{iz}=B_{zi}=t_z/(i-z)\) for old \(i\), and set the whole new-to-new
block to zero. The marks are \[
p_1=x_1^2=w_1+w_2-12w_3,\quad
p_2=x_2^2=w_1+2w_2+4w_3,\quad
p_3=x_1x_2=-22w_3.                                      \tag{7.1}
\] They have determinant \(-22\). The old graph is connected because the
\(v_i\) are distinct; every nonzero added coupling connects to all old
vertices.

The family also has a useful rank profile. Let \(a\) be one on the
twelve old labels and zero on the added labels, and let \(v\) consist of
the old seed values followed by the corresponding couplings. With the
actual label diagonal \(\Lambda\), direct calculation gives \[
                         [\Lambda,B]=av^{\mathsf T}-va^{\mathsf T}.
\] The vectors \(a,v\) are independent because the old seed values are
not all equal. Hence this commutator has rank two. The first and last
ranks in the \(\kappa\)-vector are \(d\), since the first slice is the
identity. Its middle matrix is \[
\mathcal K=
\begin{pmatrix}
0&B&-\Lambda\\
-B&0&I\\
\Lambda&-I&0
\end{pmatrix}.
\] The equation \(\mathcal K(u,v',w)=0\) forces \(v'=\Lambda u\),
\(w=Bu\), and \([\Lambda,B]u=0\). Thus
\(\operatorname{rank}\mathcal K=2d+
\operatorname{rank}[\Lambda,B]=2d+2\), and \[
                              \kappa=(d,2d+2,d).
\] This satisfies the known necessary middle-rank bound for
smoothability, so that obstruction does not distinguish the
nonsmoothable members proved below \citep[§1.1 and Theorem
1.2]{ErmanVelasco}.

\textbf{Theorem 7.1 (uniform application).} The old core has injective
\(L_O\). For every real label \(\lambda\ge13\) and every
\(u\in\mathbb C^*\), the one-label core has
\(\operatorname{rank}L_\lambda(u)=78\). For every real \(z\ge13\),
\(w\ge z+1\) and arbitrary \(t_z,t_w\in\mathbb C^*\), the two-label core
has \[
                         \operatorname{rank}L_{z,w}(t_z,t_w)=84.
                                                               \tag{7.2}
\] Consequently, for integer labels in \(\{1,\ldots,d\}\) with at most
two nonzero added couplings, Theorem 2.1 applies at every parameter.
Writing \(k\) for the number of active added labels, the core length is
\(16+k\), the isolated count is \(q=d-12-k\), and the full length is
\(d+4\). Every such algebra is nonsmoothable; it is cleavable exactly
when \(q>0\).

This theorem is computer assisted through explicit rational and integer
polynomial certificates. The structural reductions and the implications
of their exact outputs are proved next. The supplied programs regenerate
the outputs from the seed; no numerical sampling is used to infer
uniformity.

The restriction to this special family matters. For any core with slices
\(I_r,\Lambda,B\) and rank-two commutator, the same calculation gives
\(\kappa=(r,2r+2,r)\). If \(4\le r\le11\), the nonsingular first slice
and \citep[Theorems 1.2 and 1.4(2)]{ErmanVelasco} make the necessary
rank conditions sufficient for smoothability. Such a core cannot have
TNT, by \citep[Theorem 4.5]{Jelisiejew2019}. This deduction explains why
the general-net result of Corollary 3.1 cannot simply be restricted to
the rank-two locus, and is consistent with the certified seed beginning
at \(r=12\).

\subsection{7.2 The seed and the divided-column
identity}\label{the-seed-and-the-divided-column-identity}

For the seed, the full marked weight-\(-1\) matrix has 1008 columns and
rank 996 modulo 101. All rational denominators are units modulo 101. A
nonzero minor gives characteristic-zero rank at least 996. The twelve
independent translation tangents give nullity at least 12, so the rank
is exactly 996. Equation (3.6) then proves injectivity of the 72-column
\(L_O\).

For an added label \(z\), the vector \(k_z\) from (3.7) satisfies \[
                           L(\mathbf t)k_z=t_zg_z,       \tag{7.3}
\] where \(g_z\) is independent of every coupling. This follows by
substituting \(H_{iiz}=1\) for \(i\ne z\), with \(H_{zzz}=0\) and all
other unordered \(H\)-entries zero, in (3.5). The second-slice
differences vanish; the surviving third-slice terms are multiples of
\(B_{iz}\). Replace the corresponding \(\tau_z(w_3)\) column by \(k_z\)
in a unimodular column matrix \(P\), and replace \(Lk_z\) by \(g_z\) to
form \(N\). Then \[
                 LP=N\Delta,\qquad \det P=1,              \tag{7.4}
\] where \(\Delta\) has the relevant couplings on its distinguished
diagonal entries and ones elsewhere. This is invertible on the active
coupling torus. Boundary ranks require a separate argument or a left
inverse for \(N\).

\subsection{7.3 One-label injectivity}\label{one-label-injectivity}

Take the two ordered greedy sets of 78 independent rows of \(N_{14}(0)\)
over \(\mathbb F_{257}\), traversed forward and backward. Keep those row
orders for the generic actual label \(\lambda\). The corresponding exact
maximal minors are \[
F_\lambda(u)=f_0+f_2u^2+f_4u^4,\qquad
G_\lambda(u)=g_0+g_2u^2+g_4u^4
\] over \(\mathbb Q(\lambda)\). Their final coefficient denominators
have roots only among \(1,\ldots,12\). The scale \(D(\lambda)^3\), with
\(D(\lambda)=27720\prod_{i=1}^{12}(\lambda-i)\), clears the matrix
integrally.

Put \(y=u^2\), and write \(f=ay^2+by+c\), \(g=dy^2+ey+f_*\). Set
\(A_*=af_*-cd\), \(B_*=ae-bd\), \(C_*=bf_*-ce\). The identity \[
\begin{aligned}
A_*^2-B_*C_*
={}&(-dA_*+eB_*+dB_*y)f\\
 &+(aA_*-bB_*-aB_*y)g
\end{aligned}                                                   \tag{7.5}
\] involves no division by a leading coefficient. Its left side is the
four-by-four Sylvester determinant. Exact evaluation gives \[
\kappa\,
\frac{(\lambda-11)(\lambda-12)^7P_{99}(\lambda)}
 {(\lambda-1)^{14}(\lambda-2)^{13}
  \prod_{i=3}^{9}(\lambda-i)^{11}(\lambda-10)^9},
\qquad \kappa\in\mathbb Q_{>0},
\] where \(P_{99}\) is a primitive integer polynomial of degree 99. All
100 coefficients of \(P_{99}(13+h)\) are strictly positive. This defines
\(P_{99}\) exactly through the two fixed minors and the displayed factor
removal; its full coefficients are in the computational supplement.

Thus (7.5) is nonzero for every \(\lambda\ge13\). The two minors cannot
have a common complex zero, even if a specialized leading coefficient
vanishes. It follows that \(N_\lambda(u)\) has rank 78 for every complex
\(u\). Equation (7.4) gives the asserted rank at \(u\ne0\) and rank 77
at \(u=0\).

\subsection{7.4 Two-label injectivity}\label{two-label-injectivity}

Here \(L\) is \(2240\) by \(84\). Write \(c_i=s_i(w_3)\) and take
\(A=(1,\ldots,1,0,0)\) and \(V=(v_1,\ldots,v_{12},t_z,t_w)\). The
distinct-triple second-slice equations are precisely the three-by-three
minors of the matrix with rows \(A,V,c\): \[
                         (\lambda_i-\lambda_j)B_{ij}=A_iV_j-V_iA_j.
\] Since \(v_2-v_1=22\), they have the exact solution \(c_i=a+bv_i\),
\(c_z=bt_z\), \(c_w=bt_w\). This gives an injective parametrization by
72 variables.

Apply (7.4). Write each of the four ordinary \(s,\tau\) coordinates at a
new label \(r\) as \(t_r\) times its normalized coordinate. Write
\(b_r\) for the coefficient of \(k_r\) in the new column basis. Divide
each row by the product of couplings occurring with odd multiplicity in
its triple. Changing the sign of \(x_r\), for \(r=z\) or \(w\), changes
the sign of \(t_r\) and the original \(s_r,\tau_r\) coordinates. The
normalized coordinates, including \(\eta_r=t_r b_r\) for the
distinguished column in (7.4), are invariant. Each residual row
transforms by the sign with which \(r\) occurs in its input triple. Its
monomials therefore have the corresponding exponent parity in each of
\(t_z,t_w\). Dividing by the indicated odd factors leaves only even
exponents.

Before row division the raw entries have degree at most two in the
couplings by (3.4) and (3.5). Rescaling an ordinary column or
substituting \(c_r=bt_r\) raises this bound by at most one. Each divided
distinguished column is constant by (7.4). The normalized entries have
degree at most three, so their only possible monomials are
\(1,t_z^2,t_w^2\). Thus \[
                 M=M_0+X_zD_z+X_wD_w,\qquad X_r=t_r^2-1.
\] Let \(f_i(r)=1/(i-r)\), \(q_r=\sum_{i=1}^{12}f_i(r)^2\), and
\(T_r=\sum_i f_i(r)M_0[\tau_i(w_1)]\). Hereafter \(g_r\) denotes the
normalized column \(M_0[\eta_r]\), after the row and column operations.
Write \(D_r[v]\) for the column of \(D_r\) indexed by the coordinate
\(v\). The all-row exact identities are the support condition \[
D_r[v]=0\quad\text{for }v\notin\{a,b,S_r(w_1),S_r(w_2)\}
\quad(r=z,w)
\] and the two slope identities \[
D_r[a]=-\frac{q_r}{3}(g_r-T_r),\qquad
D_r[S_r(w_2)]-rD_r[S_r(w_1)]=\frac{2g_r+T_r}{3}.           \tag{7.6}
\] The supplement checks the support condition and (7.6) coefficientwise
on all 2,240 rows and checks the 74 selected rows again in the matrix
builder. The invertible triangular shear in Appendix A changes only the
\(\eta\) and \(\tau\) coordinates. With \(v'\) the sheared vector, put
\[
\xi_r=X_rb,\qquad \pi_r=X_rp_r,\qquad
p_r=S_r(w_1)+rS_r(w_2).
\] The support condition and (7.6) give the transformed equation \[
M_0v'+\sum_{r\in\{z,w\}}
       \bigl(D_r[b]\xi_r+D_r[S_r(w_1)]\pi_r\bigr)=0.
\] Appending these four coordinates embeds the original kernel into a
76-coordinate linear kernel. Its vectors from the original kernel
satisfy \[
                         b\pi_r-p_r\xi_r=0\quad(r=z,w).  \tag{7.7}
\]

A fixed set of 74 rows, specified in Appendix A, gives a matrix
\(K=[U\mid V_*]\) with a square 74-column block \(U\). All denominators
are cleared by \[
D(z,w)^3,\qquad
D(z,w)=27720(w-z)\prod_{i=1}^{12}(z-i)(w-i),
\] which is positive on the stated real region. Exact elimination of a
constant 60-column block and further explicit nonzero pivots reduces
\(K\) to a \(6\) by \(8\) polynomial matrix \(\mathscr C\). Every
removed factor is a nonzero constant or a product of \(z-i,w-i,w-z\)
with \(i\le12\). The column scales are part of the coordinate change. In
the final coordinates
\((\widehat a,B,P_z,P_w,\Xi_z,\Pi_z,\Xi_w,\Pi_w)\), (7.7) becomes \[
16632W_{12}B\Pi_z-P_z\Xi_z=0,\qquad
16632Z_{12}B\Pi_w-P_w\Xi_w=0,                              \tag{7.8}
\] where \(Z_{12}=\prod_i(z-i)\) and \(W_{12}=\prod_i(w-i)\). The
factors in (7.8) retain the earlier column clearings.

Let \(A_6\) be the first six columns of \(\mathscr C\). The exact
determinant identity is \[
             \det A_6=c_0(w-z)Z_{12}^{\,3}\Pi_{79}(z,w),
             \qquad c_0\in\mathbb Z_{>0}.                 \tag{7.9}
\] Adjugate back-substitution gives two polynomial kernel columns. After
dividing their common factors, substitute them into (7.8) and remove
common nonzero factors from each binary quadratic. The resulting
homogeneous binary quadratics \(q_z^*,q_w^*\) satisfy \[
\operatorname{Res}(q_z^*,q_w^*)
=349920(w-z)^2W_{12}^{\,2}\Pi_{79}^{\,2}\Theta_{244}(z,w).
                                                               \tag{7.10}
\] The root-audit program uses a further normalization. It removes
\(36(w-z)\) from each of the cross-combinations
\(X=\alpha_z\gamma_w-\gamma_z\alpha_w\),
\(Y=\alpha_z\beta_w-\beta_z\alpha_w\) and
\(Z=\beta_z\gamma_w-\gamma_z\beta_w\), where the quadratic coefficients
are written in the \(u^2,uv,v^2\) order. It verifies the degree-426
resultant \(270W_{12}^2\Pi_{79}^2\Theta_{244}\). Restoring the common
factor in \(X^2-YZ\) gives (7.10), of degree 428. The supplement
supplies the primitive coefficient maps and the exact factors defining
both normalizations. The replay regenerates the expanded resultant.

Under \(z=13+h\), \(w=14+h+j\), the primitive polynomial \(\Pi_{79}\)
has 2775 nonzero coefficients, all positive; the primitive
\(\Theta_{244}\) has 22632 nonzero coefficients, all positive. Both
constant coefficients are positive. Thus (7.9) and (7.10) are nonzero
throughout \(h,j\ge0\), including both boundaries. This also justifies
every division by \(\Pi_{79}\) in the recorded kernel and quadratic
normalizations on this region.

The selected linear kernel is two-dimensional and parametrized by the
two adjugate columns. The nonzero homogeneous resultant excludes a
nonzero projective parameter satisfying both necessary equations,
including a parameter at infinity. The injected original kernel is
therefore zero for every nonzero complex coupling pair. This proves
(7.2). No exceptional label pair remains in the specified region. The
geometric conclusions now follow from Theorem 2.1, using the actual
isolated-generator model rather than a core-only inference.

\subsection{7.5 A separate fixed three-label
theorem}\label{a-separate-fixed-three-label-theorem}

\textbf{Theorem 7.2.} For the fixed actual labels \(1,\ldots,15\), let
\((t,u,r)=(t_{13},t_{14},t_{15})\). The normalized 90-column matrix has
determinantal ideals \[
I_{90}(L)=(tur),\quad I_{89}(L)=(tu,tr,ur),\quad
I_{88}(L)=(t,u,r),\quad I_{87}(L)=(1).                     \tag{7.11}
\] Every algebra in this three-dimensional parameter family is
nonsmoothable. It is cleavable precisely on \(tur=0\). On the active
torus the completed local ring is a power-series ring in 366 variables.

To prove (7.11), use (7.4) with three distinguished coupling columns.
Exact constant-pivot operations reduce the divided matrix \(N\) to eight
residual columns. Polynomial row multiples span all eight constant unit
rows over \(\mathbb Q[t,u,r]\). Back-substitution therefore supplies a
polynomial left inverse \(QN=I_{90}\). Cauchy--Binet, applied to
\(LP=N\Delta\) and to \(\Delta=QLP\), gives \(I_j(L)=I_j(\Delta)\) in
both directions. Counting the unit and coupling diagonal entries of
\(\Delta\) gives (7.11) as ideal equalities, without passing to
radicals. Boundary cores have zero, one, or two active labels and are
covered above. The torus core is injective by the left inverse, so
Theorem 2.1 gives the geometric conclusions and \(G+d=3(120-3)+15=366\).

This statement is restricted to labels \((13,14,15)\); it does not claim
a uniform theorem for arbitrary triples. Likewise, the stronger
two-label ideals \(I_{84}=(t_zt_w)\), \(I_{83}=(t_z,t_w)\),
\(I_{82}=(1)\) are certified on the fixed \((14,16)\) plane. They are
not inferred uniformly from the torus-rank theorem.

\section{8. Explicit comparison with based-algebra
equations}\label{explicit-comparison-with-based-algebra-equations}

Set \(n=d+3\), and use the ordered basis \(e_0=1\), \(e_i=x_i\) for
\(1\le i\le d\), \(e_{d+a}=w_a\) for \(1\le a\le3\). In the full
polynomial ring on structure constants \(c_{ij}^k\), let \(J_{\rm law}\)
be generated by \[
c_{ij}^k-c_{ji}^k,\quad c_{0i}^k-\delta_i^k,\quad
\sum_{\ell=0}^{n}
(c_{ij}^{\ell}c_{k\ell}^a-c_{ik}^{\ell}c_{j\ell}^a).
                                                               \tag{8.1}
\] All indices range from 0 to \(n\); redundant equations may be
retained. This is the unreduced based-algebra presentation
\citep[Proposition 5.2]{IMP}, following \citep{Poonen}.

For the concrete seed, impose for every output index \(k\) the equations
\[
\begin{aligned}
c_{11}^k&=\delta_{k,d+1}+\delta_{k,d+2}-12\delta_{k,d+3},\\
c_{22}^k&=\delta_{k,d+1}+2\delta_{k,d+2}+4\delta_{k,d+3},\\
c_{12}^k&=-22\delta_{k,d+3}.
\end{aligned}                                                   \tag{8.2}
\] In particular, scalar and degree-one outputs in these products are
zero. Write \(I_{\mathrm{marks}}\) for this entire ideal of marks. The
scheme
\(\operatorname{Spec}\mathbb C[c]/(J_{\rm law}+I_{\mathrm{marks}})\) is
exactly the chart in Section 3.1, since \[
w_3=-p_3/22,\quad
w_2=p_2-p_1+\tfrac8{11}p_3,\quad
w_1=2p_1-p_2-\tfrac{14}{11}p_3.
\] The inverse maps construct the quotient from its law and recover the
law from its quotient basis. They fix generators and basis elements over
arbitrary base rings. There is no frame-group quotient and no discarded
smooth factor.

The base point has the unit constants prescribed by (8.1), the \(VV\)
constants (2.1), and all other nonunit products zero. Recenter every
constant by its value there, and localize at that maximal ideal.
Products involving \(W\) remain variables in this local ring.

There is also an explicit ring map from the coordinate ring of this
chart to the model ring. Write \(m_{rs}^t\) for the law (5.1). In its
old basis form the matrix \(T\) with columns \(1,g_i,w'_a\), where the
\(w'_a\) are reconstructed from the three marked \(g\)-products by the
same fixed inverse marking matrix. On the determinant opens of Section
5.1, \[
c_{ij}^a\ \longmapsto\
 \sum_{r,s,t}(T^{-1})_{at}T_{ri}T_{sj}m_{rs}^t.             \tag{8.3}
\] The structure constants on the right satisfy every equation in (8.1)
and (8.2). At the origin \(T=I\). Sections 4 and 5 prove that this
actual ring map induces the associated-graded and completed
isomorphisms, with the specified linear coordinates.

This resolves the comparison at the scheme level. The known chart does
not by itself remove the need for the core-injectivity calculation, the
independence modulo all correction terms, or the two initial-ideal
inclusions. The resulting classification is a nontrivial local
simplification of that chart.

For precision, the reduced coordinate-ring lines in the checked version
of IMP's Theorem 5.7 print \(i<j\), whereas the earlier definition and
coordinate count require diagonal inputs as well. We use the full
presentation (8.1), so the comparison does not depend on an unverified
correction of that notation. Diagonal coordinates cannot simply be
omitted: over dual numbers the law \(e_1^2=\epsilon e_2\) with all other
nonunit products zero is associative and changes only a square
coordinate.

Erman--Velasco's Example 1.7(2) already exhibits two components meeting
at a nonsmoothable point, using a different core and an isolated
square-zero variable. Their Example 1.7(3) and Theorem 7.1 give
point-peeling criteria for a prescribed homogeneous residual embedding
\citep[§7]{ErmanVelasco}. In the present family the identity slice gives
\(\kappa_0=d\), so Theorem 7.1(1) does not yield a nontrivial peel with
smaller residual embedding dimension.

Their converse also concerns homogeneous residual ideals. By
\citep[Theorem 7.1(2)]{ErmanVelasco}, deforming to their homogeneous
one-point peeling locus would force \(\kappa_0\le d-1\). In our
one-point splitting at zero graded velocity, with \(Y=\rho=0\), the
residual support is at the origin. The images of the unsplit generators
are independent modulo \(W\), and \(X_z\) maps to \(-\mu_{zz}/b_z\) in
\(W\). The core marks express the nonzero \(\mu_{zz}=w_1+\lambda_z w_2\)
as a quadratic in the unsplit generators. Any affine-linear polynomial
vanishing on the residual scheme must have zero constant term, then zero
coefficients on every unsplit generator by reduction modulo \(W\), and
finally zero coefficient on \(X_z\). A homogeneous residual ideal of
embedding dimension \(d-1\) in \(\mathbb A^d\) would contain a nonzero
linear form. The absence of an affine-linear relation is invariant under
affine changes of ambient coordinates. The shared-variable equations in
Theorem 2.1 describe these more general embedded residual schemes.

Later connected-sum results do not directly replace this calculation.
Oszer's union theorem concerns negative deformation functors; the
checked connected-sum setting requires Gorenstein factors of socle
degree at least three \citep[Theorem 5.12, Setting 6.1, Theorem
7.1]{Oszer2026}. A single isolated extension here is a socle quotient of
\(A_R\times_{\mathbb C}\mathbb C[z]/(z^3)\), with core socle dimension
three and socle degree two. The checked ray-cleavage theorem of
Gałązka--Keneshlou--Šivic requires a final string of ones in the Hilbert
function \citep[Theorem 3.6]{GKS2025}. These hypotheses do not cover
\((1,d,3)\). This focused comparison supports the stated contribution,
while an outside specialist may identify additional relevant work.

The smallest general core belongs to the established length-eight
theory. \citep[Theorems 1.1 and 1.3]{CEVV2009} describe the \((1,4,3)\)
component and, in ambient dimension four, its Pfaffian divisor
intersection with the smoothable component. Their Theorem 1.4 gives
set-theoretic chart equations; Remark 1.5 does not settle reducedness of
the entire Hilbert scheme. These statements should not be read as
completed-local-ring calculations at every intersection point.

At lengths nine and ten, \citep[Theorem 0.1 and Table 1]{GKS2025}
classify the component types, including the elementary \((1,5,3)\) and
\((1,6,3)\) types when the ambient dimension is respectively at least
five and six, and the types obtained from smaller elementary factors by
adjoining reduced points. For example, at length ten the nonsmoothable
types are a \((1,4,3)\) factor plus two points, a \((1,5,3)\) factor
plus one point, and a \((1,6,3)\) factor, subject to those
ambient-dimension bounds. The first type exists already in ambient
dimension four. The smoothable component is additional.

Corollary 2.3 identifies which such types pass through the specified
padded point and gives their completed component ideals and branch
multiplicities there. The existence of the small-length component types
and generic TNT cores is prior work; the asserted local contribution is
the simultaneous shared-variable presentation and its consequences at
these specified points.

\section{9. Concrete geometry and
scope}\label{concrete-geometry-and-scope}

For \(d=14\) with active labels chosen from \(\{13,14\}\), one has
\(G=306\). If both couplings are nonzero, the completion is regular of
dimension 320. If exactly one coupling vanishes, it is \[
\frac{\mathbb C[[U_1,\ldots,U_{307},C_1,\ldots,C_{13},b]]}
     {(bC_1,\ldots,bC_{13})}.
\] The two branches have dimensions 320 and 308 and meet in dimension
307. Turning on \(b\) separates one point and leaves a length-17 local
factor.

At the origin of that coupling plane, \(q=2\) and \(M=25\). There are
295 free \(U\)-variables, 25 edge variables, and two square variables.
The four branch dimensions are \(320,308,308,297\). The branches indexed
by the two singleton subsets meet in dimension 295. A singleton branch
and the double-splitting branch meet in dimension 296. All four meet in
the same regular 295-dimensional coordinate space. The edge joining the
two isolated labels is a single variable annihilated by both square
variables; duplicating it changes these intersections.

Corollary 2.3 groups these four formal branches into three global
components through the point. Their dimensions are \(320\), \(308\), and
\(297\), and they have respectively one, two, and one formal branches
there. In particular, the two singleton branches belong to the same
irreducible global component. When \(q>0\), the local ring and its
completion are reduced, nonnormal, and not Cohen--Macaulay.

These examples distinguish the geometry of an algebra from the geometry
of its Hilbert-scheme point. The finite algebras remain nonsmoothable
even at regular Hilbert-scheme points, and some nevertheless permit a
point to split off. The global statement counts components through this
point; it is not a classification of all nets of three quadratic forms.

\section{Appendix A. Computational specification and
verification}\label{appendix-a.-computational-specification-and-verification}

The supplement is part of the computer-assisted application. The
mathematical inputs are the integer seed above, the actual labels, the
six-column-per-label definition (3.4)--(3.5), and the stated exact row
operations. The supplement lists the software dependencies and the exact
regeneration checks. The full structural checker verifies (7.6), the
selected matrix builder rechecks its selected rows, and the weight
checker verifies the separate column scales in (7.8).

For the two-label linearization, order the first 60 coordinates as five
per old label: \[
s(w_1),s(w_2),\tau(w_1),\tau(w_2),\tau(w_3).
\] They are followed by \(a,b\) and, at each new label, \[
S(w_1),S(w_2),\widetilde\tau(w_1),\widetilde\tau(w_2),\eta.
\] The shear used in (7.6) is \[
\begin{aligned}
\eta'_r&=\eta_r+\frac{X_r}{3}
                    (2S_r(w_2)-q_ra),\\
\tau_i(w_1)'&=\tau_i(w_1)
 +\sum_{r=z,w}\frac{X_rf_i(r)}3(S_r(w_2)+q_ra).
\end{aligned}
\] The per-label support condition in Section 7.4 and (7.6) leave the
four slope columns in the transformed equation. Move positions
\(60,61,62,63,67,68\) to the end, preserving relative order, and append
the four columns \(D_z[b],D_z[S_z(w_1)],D_w[b],D_w[S_w(w_1)]\). The 74
selected zero-based rows, in order, are \[
\begin{gathered}
6,10,14,18,22,26,30,34,38,42,46,50,\\
54,59,62,63,66,67,70,71,74,75,78,79,\\
82,83,86,87,90,91,94,95,98,99,102,103,\\
106,107,111,159,203,243,279,311,339,363,383,399,\\
411,419,426,430,434,438,442,446,450,454,458,462,\\
466,470,475,523,567,607,643,675,703,727,747,763,775,783.
\end{gathered}
\] This fixes \(K\) without an unspecified minor selection. The
supplement specifies every subsequent compression and records the exact
column weights, polynomial kernel identities, and determinant/resultant
coefficient maps.

The following polynomial data specify the certificates used above.

\[
\begin{array}{c|r|r}
\text{Polynomial}&\text{Degree}&\text{Positive nonzero shifted coefficients}\\
\hline
P_{99}&99&100\\
\Pi_{79}&79&2775\\
\Theta_{244}&244&22632
\end{array}
\] The bivariate certificates have positive constant coefficients and
zero negative shifted coefficients. Original nonzero-term counts are
1550 for \(\Pi_{79}\) and 15129 for \(\Theta_{244}\).

The verification report in the companion identifies the exact inputs and
executable specifications for these certificates. It distinguishes the
complete original arithmetic replays from the targeted checks repeated
for this edition.

\section{Appendix B. Scope, further extensions, and
assurance}\label{appendix-b.-scope-further-extensions-and-assurance}

\subsection{Scope and further
directions}\label{scope-and-further-directions}

The completed-ring theorem assumes a marked simple-spectrum chart and a
core with trivial negative tangents. Corollary 3.1 gives generic
existence in each core dimension at least four. Whether the core
condition holds on a prescribed spectral stratum requires a separate
argument. The uniform certificates in Section 7 cover at most two active
added couplings in the stated label region and include a separate triple
with fixed labels.

\subsection{Research standard and
verification}\label{research-standard-and-verification}

This paper follows Robert Barritz's published research and verification
protocol, the \emph{AI Assisted Mathematical Research Public Release
Standard} (AIM-R), version 2.6, editorial edition 2 \citep{AIMR}.
Theorem 2.1, its branch and component consequences, and the core
applications have candidate status. The general argument uses the full
marked associativity equations and the actual family in Sections 3--6.
The explicit applications also use the exact rank and polynomial
certificates in Section 7 and Appendix A. The verification report maps
the claims to these premises and records the coverage of the analytical
and computational checks.

\subsection{AI assistance and review}\label{ai-assistance-and-review}

Robert Barritz directed the investigation and is responsible for the
manuscript and corrections. OpenAI GPT and Codex assisted with
mathematical development, source checking, computation and writing.
Claude (Anthropic) provided adversarial review and independent tangent
and obstruction checks. Independent GPT reviews reconstructed the
completed-local-ring proof and assessed the certificates. The review of
the preceding edition identified the two-label proof clarification and
two replay defects. The verification report identifies the reviewed
editions and the scope of each review.

\subsection{Tools and computational
resources}\label{tools-and-computational-resources}

Replay uses Python with SymPy and NumPy, and Node.js for companion
checks. The verification report lists versions and the scope of each
check.

\subsection{Reproducibility and supporting
material}\label{reproducibility-and-supporting-material}

The companion archive \nolinkurl{FAS_PAPER_P01_R07_SUPPORT.zip} contains
the editable source, certificate inputs and results, portable replay
programs, and the report at
\path{Verification_and_Reproducibility_Report.md}.

\subsection{Reuse and declarations}\label{reuse-and-declarations}

Original article text and original supporting material are offered under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}.
Third-party material retains its rights and attribution.

\subsection{Corrections}\label{corrections}

Report corrections at \url{https://tally.so/r/XxVr7O} with the edition
and affected statement. Released editions are preserved and substantive
corrections linked to the affected version.

\bibliography{references.bib}

\end{document}